\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{The order of clause exchange}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Order of Clause Exchange in Polynomial Calculus},
  pdfkeywords={proof complexity, polynomial calculus, clause exchange, finite fields, decision trees, lower bounds, schedules}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\Root}{\operatorname{Root}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\poly}{\simeq_{\mathrm{pol}}}
\newcommand{\flatm}{\mathsf F}
\newcommand{\tree}{\mathsf T}
\newcommand{\guard}{\mathsf G}
\newcommand{\Ninf}{\mathbb Z_{\ge 0}\cup\{\infty\}}
\newcommand{\nextp}{\operatorname{next}}
\begin{document}
\title{The Order of Clause Exchange\\[2pt]
in Polynomial Calculus}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-1.15em}
\begin{abstract}
When can the order of two algebraic proofs be reversed without losing
a polynomial cost bound? We study polynomial calculus with resolution
over a finite list of prime fields. Each field may publish certified
clauses in prescribed batches. For flat proofs, decision trees with
exchange, and guarded proofs with a paid coverage check, we give a
polynomial-time criterion for simulation on every input. It compares
subsequences of field labels and records whether all branches must
share a terminal field. Each failed simulation has a linear-size CNF
family of bounded width and bounded occurrence separating polynomial
from exponential cost. The proof preserves earlier queries while moving
a local obstruction between sparse linear systems. We classify the
three sets of feasible schedules of one family and their minimum
batch counts. Branch-dependent terminal choices save at most one
batch, and this bound is attained at every fixed tree budget.
\end{abstract}

\noindent\textbf{Keywords.} Proof complexity, polynomial calculus, clause exchange,
finite fields, decision trees, subsequences.

\noindent\textbf{2020 Mathematics Subject Classification.} 03F20, 03F07, 68Q17.

\section{What does the order of exchange buy?}

Suppose a calculation over $\F_2$ can supply a lemma needed by a
calculation over $\F_3$. Reversing the order leaves both methods
available. Can the reversed schedule always recover a short proof by
choosing different lemmas? A second question arises when one input bit
tells us which field can finish the argument. Choosing a field after
seeing the bit could save a whole batch of communication.

Every field sees the same Boolean input. Each message is a clause,
and the sender pays for its proof each time it is certified. We compare
schedules without prescribing the clauses, the proof dependencies or
the strategy for querying bits.

\hl{A running example}
Write $23$ for one batch over $\F_2$ and a final
refutation over $\F_3$. A phase $\{2,3\}$ allows either field. A tree
may finish its branches over different fields. A flat proof chooses
one for the entire input. Each row of Table~\ref{tab:example} uses
a single family across all columns. A power repeats a phase.

\begin{table}[H]
\centering\small
\caption{Polynomial cost ($+$) and eventual exponential cost ($-$).
A word specifies a required order. Braces in the headings denote one
phase with a choice of field.}\label{tab:example}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Required words & Flat $23$ & Flat $32$ & Flat $\{2,3\}$ &
Tree $\{2,3\}$ & Flat $\{2,3\}^2$ & Tree $\{2,3\}^2$\\
\midrule
$23$ & $+$ & $-$ & $-$ & $-$ & $+$ & $+$\\
$2$ and $3$ & $+$ & $+$ & $-$ & $+$ & $+$ & $+$\\
$23$ and $32$ & $-$ & $-$ & $-$ & $-$ & $-$ & $+$\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{6\baselineskip}
In the last row, input bits select one of the two orders. A tree
reads these bits and uses the indicated order. A flat proof must
handle both choices with a common terminal field. Three phases
suffice. Theorem~\ref{thm:tests} rules out \emph{every} polynomial-cost
two-phase flat proof, including ones using different lemmas.

\hl{The results}
Theorem~\ref{thm:order} gives the exact simulation test. For its upper
bound we reschedule a dependency graph and account for all repeated
native deductions. For the converse we build formulas on which a proof
cannot find a shortcut. The key step moves the obstruction from one
system of equations to the next while preserving a small set of values
already seen by the proof. This handles arbitrary interleavings of queries
and exchange.

Theorem~\ref{thm:laws} characterizes the sets of successful schedules.
For a successful flat schedule, short proofs can choose a final
field anew at each size. If all failures are eventually exponentially
expensive, one fixed final field suffices for the whole family.
Theorem~\ref{thm:counts} translates the distinction into conditions
on the three minimum batch counts. To realize general counts, one
can cycle among families with eventual exponential rejection.
For $s$ fields, Theorem~\ref{thm:sharp} gives the exact worst-case
number of families needed in this representation,
$\binom{s}{\lfloor s/2\rfloor}$.

\subsection{Relation to earlier work}

Polynomial calculus and its extension by complementary variables
provide the native proof systems \cite{CEI,ABRW}. Buss, Grigoriev,
Impagliazzo and Pitassi \cite{BGIP} established linear degree gaps
between distinct prime characteristics. The roots of unity and
proportionality classes in Lemma~\ref{lem:char} build on this method.
Expansion and local reductions play central roles in degree lower
bounds \cite{AR,MN,Fil}, with connections to size \cite{IPS} and
constraint satisfaction \cite{AO}. For the first query to a pair of
shares we use a property familiar from non-authoritarian substitutions
\cite[Definition~2.5]{FL}. Either answer leaves every decoded value
possible. Here we also need one restriction that works for all the
paid deductions on the chosen path.

\hl{The closest single-phase construction}
Berkholz and Grohe \cite[proof of Theorem~6.1 in the full version]{BG}
use two possible charges, $(1,0)$ and $(0,1)$, over
$\mathbb Z_2\times\mathbb Z_3$. Lichter and Pago \cite{LP} encode a
disjunction of constraint systems. Conneryd, Ghannane and Pang
\cite[Section~1.3, footnote~2 in the full version]{CGP} point out
that restriction to one of two Tseitin contradictions gives linear
polynomial calculus degree over each fixed field. These constructions
anticipate the idea behind the second row of Table~\ref{tab:example}.
For longer words, a restriction to the wrong field at the start would
leave the earlier certified clauses unaccounted for. The extra step
here is Lemma~\ref{lem:move}. It changes the live characteristic while
retaining the queried values and a tuple falsifying a proposed message.
Section~\ref{sec:lower} uses this step separately for each task.

\hl{Exchange and proof checking}
Cooperating decision procedures \cite{NO}, proof systems for SMT
solvers \cite{RKG} and heterogeneous backdoors \cite{SS,GMO} all
address ways to combine methods. Distributed SAT proofs \cite{Mic}
and the PalRUP framework \cite{GDS} address proof production and
checking when solvers share clauses. Here the order of field access
is prescribed globally. We ask how the best proof cost changes when
that order changes, even if the proof is redesigned from scratch.

\hl{Variation across schedules and sizes}
We use standard subsequence automata \cite{BGS}, Higman's theorem
\cite{Hig} and a symmetric chain decomposition \cite{dB}.
Riis \cite{Ri} studies variation with size for uniform polynomial
consequences under an explicit coefficient-list convention. We count
nonzero monomials in expanded lines and allow arbitrary families.
This permits cycling among finitely many families. The distinction
of interest here is how such cycling affects the choice of a common
terminal field.

\section{Proofs and schedules}\label{sec:proofs}

Fix a nonempty finite set $S$ of primes. A field label $p$ always means
$\F_p$. The input $F$ is an unsatisfiable CNF on Boolean bits. Write
$N$ for one plus its number of bits, clauses and literal occurrences
combined. All proof variables correspond to input bits or their formal
complements. We allow the empty clause and omit tautologies and duplicate
literals.

\hl{Native proofs}
Polynomial calculus with resolution (PCR) uses $x,\bar x$ for each
bit, with axioms $x^2-x$, $\bar x^2-\bar x$ and $x+\bar x-1$.
A polynomial line denotes an equation to zero. The axiom for a clause
$C$ is its falsity monomial $P_C$, the product of $\bar x$ for positive
literals and $x$ for negative literals. Thus $P_{\emptyset}=1$.
The rules are binary linear combination over the field and multiplication
by a single variable, including a complement. A refutation ends in $1$.
A line costs one plus its number of monomials after expansion and
collection. We allow references to any earlier line of the same
certificate. Every certificate is paid for separately.

To certify $C$, refute the premises with the units falsifying $C$.
For instance, to force $x=1$ the extra unit has axiom $\bar x$.
An exported clause costs its certificate plus $1+|C|$. This convention
charges long clauses even when their falsity monomials have only one
term. All terminal refutations are paid for. A Boolean restriction
substitutes constants for both indicators of an assigned bit.
The remaining original bits stay available, even those absent from
the surviving clauses. This convention applies at every tree node
and in every guarded context.

\begin{definition}[Schedules and modes]\label{def:modes}
A schedule $a=A_1\cdots A_h$ is a nonempty string of nonempty subsets of
$S$. The first $h-1$ positions are simultaneous export batches. The last
is the terminal phase. Batches can be empty. A resource is a pair of
a mode and a schedule. In all three modes, each export certificate
at position $i<h$ uses one field in $A_i$.
\begin{enumerate}
\item In a \emph{flat} proof $(\flatm,a)$ each export at position $i<h$
uses the input and clauses from strictly earlier
batches. One field in $A_h$ refutes the input with the available exports.
Publishing the empty clause still requires a terminal refutation.
\item In a \emph{tree} proof $(\tree,a)$ an internal node queries an
unassigned original bit and has both children. A node may publish
clauses on the remaining bits before its query or final refutation.
Premises are the restricted input and restricted earlier-batch exports
on that path, including earlier batches at the node. Batch labels
are nondecreasing on each path. No batch counter is reset. Each leaf
chooses its own field in $A_h$. Pay for every node and all its proof
work. Incomparable branches share no additional clauses.
\item In a \emph{guarded} proof $(\guard,a)$ an export in batch $i$
chooses a consistent partial assignment $\rho$ and certifies $C$
on the remaining bits under $\rho$ from the input and earlier global
exports, all restricted by $\rho$. Publish and charge the entire clause
$\neg\rho\vee C$, where $\neg\rho$ excludes the assignment.
The terminal phase allows a list of local refutations under arbitrary
such assignments in fields of $A_h$, using the restricted input
and restrictions of strictly earlier global exports. Each produces a paid clause
$\neg\rho$. These discharges cannot use each other. Finally one field
in the ambient $S$ supplies a paid coverage refutation from $F$, the
earlier exports and the discharges. The list can be empty.
\end{enumerate}
\end{definition}

In all modes a batch may contain any finite number of certificates.
There is no use of another publication from the same batch. Schedule
descriptions and empty slots are external to proof cost. Coverage is
an algebraic refutation and may use the input even if the contexts do
not cover the Boolean cube by themselves.

We write $2^{\Omega(n)}$ for a lower bound by $2^{cn}$ for some
$c>0$ and all sufficiently large $n$. Let $C_x(F)$ be the minimum cost at resource $x$, also written
$C_{\flatm,a}(F)$ and similarly for the other modes. Write $x\preceq y$
if some polynomial bounds $C_y(F)$ in $2+N+C_x(F)$ on every input.
Thus the target $y$ simulates the source $x$. We use $\poly$ for
two such cost bounds in opposite directions. All conversions below
have polynomial exponents independent of schedule length.

\subsection{The comparison test}

A \emph{reduced word} is a nonempty string over $S$ with adjacent letters
distinct. It embeds in $a$ if its letters can be assigned to strictly
increasing positions allowing those letters. Let $R(a)$ be the set of
all such words. For example,
\[
 R(\{2,3\}\{3,5\})=\{2,3,5,23,25,35\}.
\]
The notation $a[p]$ replaces $A_h$ by $\{p\}$, where $p\in A_h$.
In contrast, $a\{p\}$ appends a phase. Write $aS$ for appending the
full field set. Associate with each resource a finite collection of
profiles
\begin{equation}\label{eq:profiles}
\begin{aligned}
\cV(\tree,a)&=\{R(a)\},\\
\cV(\flatm,a)&=\{R(a[p]):p\in A_h\},\\
\cV(\guard,a)&=\{R(a\{p\}):p\in S\}.
\end{aligned}
\end{equation}
Call each element of $\cV(x)$ a \emph{representative} of $x$.
It is a set of words. In the last two lines each representative comes
from a possible field for the final global refutation.

\begin{theorem}[Universal simulation]\label{thm:order}
For all resources $x,y$,
\begin{equation}\label{eq:order}
 x\preceq y\quad\Longleftrightarrow\quad
 \forall U\in\cV(x)\ \exists V\in\cV(y)\quad U\subseteq V .
\end{equation}
The test takes polynomial time in the explicit schedules and alphabet.
If it fails, there are unsatisfiable CNFs $F_n$ of size $\Theta(n)$,
bounded width and bounded variable occurrence with
$C_x(F_n)=n^{O(1)}$ and $C_y(F_n)=2^{\Omega(n)}$.
\end{theorem}

To see why the existential choice in~\eqref{eq:order} must cover
a whole set, put $A=\{2,3\}$. For the last row of
Table~\ref{tab:example}, the tree on $AA$ has the single representative
$\{2,3,23,32\}$. The two flat representatives are
\[
 R(A\{2\})=\{2,3,32\},\qquad R(A\{3\})=\{2,3,23\}.
\]
Their union is the tree profile. Neither contains both orders.
Section~\ref{sec:upper} proves sufficiency and gives the algorithm.
Sections~\ref{sec:tests}--\ref{sec:lower} establish necessity.

\section{Moving proofs between schedules}\label{sec:upper}

\subsection{Restrictions, guards and the last field}

Restricting a PCR proof gives a proof of the restricted conclusion.
A multiplication by $0$ or $1$ becomes a zero line or a reference.
Zero lines can be suppressed, using a zero coefficient as needed.
A satisfied clause disappears. If an export is falsified, its remaining
certificate proves the empty clause. These operations preserve batch
labels and increase cost by at most a constant factor. A tree restricts
by following the forced answers. When a forced query is removed,
retain the exports at that node before those of the surviving child.
Their labels are still nondecreasing. Equal labels never create a
new premise. The restricted tree has no more leaves than the original.

\begin{lemma}[Guarding a deduction]\label{lem:guard}
Suppose $C$ has a certificate under $\rho$ from restricted global
premises. In the same field one can derive $P_{\neg\rho\vee C}$ from
the global premises and certify the global clause, with polynomial cost.
\end{lemma}
\begin{proof}
Write $e_\rho$ for the product of indicators set to one by $\rho$,
one per assigned bit. Multiply the entire local calculation by
$g=e_\rho P_C$. For a surviving premise $D$ we have
$P_D=dP_{D|_\rho}$ with $d$ dividing $e_\rho$, so the desired initial
line $gP_{D|_\rho}$ is a monomial multiple of $P_D$. Boolean axioms
lift by multiplication. Each temporary unit gives a multiple of
$x\bar x$, obtained as
$x(x+\bar x-1)-(x^2-x)$. Linear combinations and multiplications
copy with the same factor $g$. The last line is $g$.

To certify the clause, its falsifying units give $z-1$ for each
factor $z$ of $g$ by complementarity. Iterating
$uz-1=z(u-1)+(z-1)$ gives $g-1$, so subtraction finishes.
If $g=1$ the derivation already ends in the contradiction.
Multiplying a line by a monomial never increases its term count.
Preparing a masked axiom takes $O(1+N)$ constant-size lines.
\end{proof}

\begin{proposition}[Terminal choice]\label{prop:choice}
For every input,
\begin{align}
 C_{\flatm,a}(F)&\poly\min_{p\in A_h} C_{\tree,a[p]}(F),\label{eq:flat}\\
 C_{\guard,a}(F)&\poly C_{\flatm,aS}(F)
 \poly\min_{p\in S} C_{\tree,a\{p\}}(F).\label{eq:ctx}
\end{align}
\end{proposition}
\begin{proof}
A flat proof gives a one-leaf tree with its actual final field,
at the cost of one extra node. Conversely, fix the terminal field $p$
of a tree. Guard each export by its path assignment in its original
slot. On a descendant path the ancestor guards restrict to precisely
the available clauses. Lemma~\ref{lem:guard} applies in batch order.
In the last field derive $e_\rho$ natively for every leaf. The two
children of a node give $e_\rho x$ and $e_\rho\bar x$. Adding and
using the complement axiom gives $e_\rho$. At the root this yields $1$.

For a guarded proof lift each local task as above. Treat all discharges
as the batch at position $h$ and keep the final coverage proof.
Conversely, on $aS$ take empty contexts for the first $h-1$ batches.
For each clause $C$ in batch $h$, restrict its certificate by the
assignment falsifying $C$. This is a local discharge with global clause
$C$. Keep the final proof for coverage. In both conversions the last
batch tasks are independent. The total lifting cost is at most
$O((2+N+s)^2)$ for original cost $s$.
\end{proof}

\subsection{Causal paths}

Color a finite directed acyclic graph by fields, writing $p_v$ for the
color of vertex $v$. A placement assigns each vertex an allowed phase.
Along an edge the phase is nondecreasing and must increase strictly
when the color changes. Let $\red$ collapse consecutive runs of equal
letters to one letter each.

\begin{lemma}[Earliest placement]\label{lem:place}
A placement exists on $b=B_1\cdots B_k$ exactly when the reduced
color word of each directed path, including one-vertex paths, belongs
to $R(b)$.
\end{lemma}
\begin{proof}
Necessity follows by reading the placement. Let $\nextp_p(t)$ be
the first position at least $t$ allowing $p$, with value $\infty$
if none exists, including when $t=\infty$. In topological order put
\[
 j(v)=\nextp_{p_v}\left(\max\bigl(\{1\}\cup
 \{j(u)+\ind_{p_u\ne p_v}:u\to v\}\bigr)\right).
\]
Every next-position map preserves nonempty finite maxima. Induction
shows that $j(v)$ is the largest of the greedy endpoints of all reduced
paths ending at $v$. An equal color keeps the old endpoint because it
is already allowed. A change searches strictly to its right. All
endpoints are finite under the hypothesis, giving the placement.
\end{proof}

\begin{proposition}[Rescheduling]\label{prop:move}
If $R(a)\subseteq R(b)$ then $b$ simulates $a$ within the flat mode
and within the tree mode.
\end{proposition}
\begin{proof}
For a flat proof make one vertex per export and one for the terminal
refutation. Draw edges from the clauses actually used to the tasks
using them. Delete vertices that do not reach the terminal vertex.
The original phases embed every reduced path. Lemma~\ref{lem:place}
therefore places the graph on $b$.

An edge within a new phase joins tasks over the same field.
For each task to be published, replay its needed same-phase ancestors
once in topological order \emph{inside that certificate}. By
Lemma~\ref{lem:guard} with empty assignment a clause can be derived
as a native monomial without its temporary units. The replay thus uses
only input and strictly earlier publications as external premises.
If the terminal task occupies the last phase, every other vertex
there reaches it along edges in that phase. All such vertices have
its field and can be replayed inside the single terminal proof. If the terminal task lands earlier, publish the empty
clause there and use its axiom in the last phase.

For cost $s$ and $B=2+N+s$, one replay costs $O(B^2)$ by the same
masking estimate, since each ancestor is processed at most once.
At most $s+1$ separate replays give $O(B^3)$. For a tree, push the
exports down to the leaves by copying the tasks on each path and
restricting them further. This leaves a query tree with one flat proof
per leaf. Reschedule each independently at total cost $O(B^4)$.
No query is moved above a premise on which its legality depends,
since a query requires only an unassigned bit.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{thm:order}]
A representative of a resource $x$ has the form $R(c)$ for a tree
schedule $c$ from~\eqref{eq:profiles}. On the given input choose such
a schedule attaining the minimum tree cost for $x$ in
Proposition~\ref{prop:choice}, using the original schedule for a tree.
By the condition on the right of~\eqref{eq:order} there is a target
representative $R(e)$ containing $R(c)$. Reschedule the tree to $e$
by Proposition~\ref{prop:move} and apply Proposition~\ref{prop:choice}
to the target. The polynomial bounds compose uniformly. The chosen
source representative may depend on the input.
\end{proof}

\hl{Useful special cases}
We have $R(a)=\bigcup_{p\in A_h}R(a[p])$.
Consequently~\eqref{eq:order} requires total inclusion
$R(a)\subseteq R(b)$ for comparisons involving only flat and tree modes.

If $R(a)\subseteq R(b)$ and $p\in A_h$, every $w\in R(a[p])$
has $\red(wp)\in R(a)\subseteq R(b)$. Choose $q=p$ if $p$ is allowed
last in $b$, and any permitted $q$ otherwise. Every embedded word
ending in $p$ still embeds in $b[q]$, since in the latter case it
ends before the last phase. Hence $R(a[p])\subseteq R(b[q])$.
This also explains why a flat source can be tested by total inclusion
against a flat or tree target. For a tree source and a flat target we
need $R(a)\subseteq R(b[q])$ for \emph{one} $q$.

\hl{Algorithm}
For two profiles, start at $(0,0,\bot)$ and store the greedy positions
in the two schedules and the last letter. For each different next letter
advance both positions strictly by the next-position maps. Discard a
transition failing on the left. A transition failing only on the right
gives a counterexample, recoverable by predecessor pointers. Otherwise
visit the resulting state. Breadth-first search finds a shortest
counterexample if there is one, since greedy matching recognizes
exactly the subsequences. There are at most
$(h+1)(k+1)(|S|+1)$ states and $|S|$ transitions per state.
With $h,k$ the two lengths after any coverage phase is appended,
next-position tables take $O((h+k)|S|)$ preprocessing time. At most
$|S|^2$ such searches give a total time bound
$O((h+1)(k+1)(|S|+1)^4)$ using indexed field labels.

\section{From a failed comparison to a formula}\label{sec:tests}

For a finite nonempty set $W$ of reduced words, say a profile $U$
passes its test if $W\subseteq U$. Thus all words in one test must
fit the same profile. A list of tests represents alternatives.

\begin{theorem}[Realization of tests]\label{thm:tests}
For any fixed finite list $W_1,\ldots,W_m$ there is a family $F_n$
of unsatisfiable CNFs of size $\Theta(n)$, bounded width and bounded
variable occurrence such that, for every resource $x$,
\begin{equation}\label{eq:test}
 C_x(F_n)=n^{O(1)}
 \quad\Longleftrightarrow\quad
 \exists i\ \exists U\in\cV(x)\quad W_i\subseteq U .
\end{equation}
On failure $C_x(F_n)=2^{\Omega(n)}$ for all sufficiently large $n$.
The bounds on width and occurrence may depend on the fixed list and
field set. Section~\ref{sec:sparse} gives a self-contained existence
proof for the matrices and a separate polynomial-time construction
using explicit expanders.
\end{theorem}

\begin{proof}[Completion of Theorem~\ref{thm:order} assuming Theorem~\ref{thm:tests}]
On failure of~\eqref{eq:order} choose $U\in\cV(x)$ contained in no
$V\in\cV(y)$. For each such $V$ take one word $w_V\in U\setminus V$.
The single test $\{w_V:V\in\cV(y)\}$ passes at $x$ and fails at $y$.
There are at most $|S|$ words, each of length at most the source
schedule length plus one. The cost gap rules out simulation.
\end{proof}

\hl{Strategy for Theorem~\ref{thm:tests}}
By Proposition~\ref{prop:choice} it suffices to build the tree
language. For a word $p_L\cdots p_0$ we make a chain of equations.
A calculation in $p_L$ forces a vector to zero. With this information
the next field forces a second vector to zero, and so on until $p_0$
finds a contradiction. Inside each test, a selector chooses
one of its words. A proof using only that test must handle every
choice, which implements conjunction of the word requirements.
Conjoining the formulas of different tests on disjoint sets of bits
allows a proof to refute any one of them. To establish the reverse
implication we must also rule out shortcuts combining several failed
tests.

A proof may send unrelated clauses or query internal variables.
We first describe
how to keep a bounded set of values consistent when moving the
unsolved equation along a chain. We then prove that a field of the
wrong characteristic cannot destroy that consistency at small cost.

\section{Sparse systems and the word construction}\label{sec:sparse}

\subsection{An affine table for each small set of columns}

For a row set $U$ of a binary matrix let $\partial U$ be the columns
incident to exactly one row in $U$. For some constant $\alpha>0$
and every large $n$ there is a $2n$ by $n$ binary matrix $M$ of row
weight at most eight and column weight at most sixteen such that
\begin{equation}\label{eq:exp}
 |\partial U|\ge |U|\qquad(1\le |U|\le 2\alpha n).
\end{equation}
Indeed, take eight independent uniform bijections from the rows to
two slots at each column, collapsing repeated edges. For $k\le 2\alpha n$
the probability that some $k$ rows meet at most $5k$ columns is at most
\[
 \binom{2n}{k}\binom n{5k}(5k/n)^{8k}
 \le [C(k/n)^2]^k
\]
for an absolute $C$. For one bijection the $k$ slots are sampled
without replacement, so the probability that they all belong to the
$10k$ designated slots is at most $(5k/n)^k$. Choose $\alpha$ small enough that $5k\le n$ and
$C(2\alpha)^2<1/2$. Splitting the sum at $\sqrt n$ shows it tends
to zero. More than $5k$ neighbors and at most $8k$ edges give at least
$k$ unique neighbors, even after collapsing edges.

Over any field $\F_p$, the quotient $\F_p^{2n}/\im M$ has dimension
at least $n$. Choose $n$ coordinate vectors independent modulo $\im M$.
Let $I_p$ be the matrix with these columns, with marked row indices
$r_p(1),\ldots,r_p(n)$. Send their classes to the standard basis
of $\F_p^n$ and extend linearly on the quotient. Composing with the
quotient map gives $H_p$ with
\begin{equation}\label{eq:dual}
 H_pM=0,\qquad H_p I_p=\mathrm{Id}_n.
\end{equation}
We use the same $M$ for all layers. The marks may depend on the field.

\begin{remark*}[An explicit alternative for fixed tests]
The argument uses only~\eqref{eq:exp} and constant bounds on the row
and column weights. To construct the family in polynomial time,
apply Hsieh et al.\ \cite[Theorem~2.2 in the full version]{HLMRZ} with imbalance parameter
$1/2$, loss $1/4$ and sufficiently large base degrees $d_R=2d_L$.
The resulting bipartite graphs have degrees $\Delta,2\Delta$ for
a fixed $\Delta\ge2$ and sides of sizes $2m,m$, where $m=\Theta(n)$
for the construction parameter $n$. For all sufficiently small
left sets $U$ (a fixed fraction of the left side),
\[
 |\partial U|\ \ge\ 2|N(U)|-\Delta |U|
 \ \ge\ (\Delta/2)|U|\ \ge\ |U|.
\]
Here $N(U)$ denotes the neighbor set. Use the binary adjacency matrix,
replacing $n$ by $m$ throughout the block construction and the bounds
eight and sixteen by $\Delta$ and $2\Delta$. Gaussian elimination finds
the marks and the maps in~\eqref{eq:dual}. Enumerating the forbidden
tuples of each bounded-arity relation takes constant time per relation
for fixed fields and tests. Thus this alternative generates $F_n$ in
time polynomial in $n$. It does not require an algorithm to recover
a finite list of tests from a language.
\end{remark*}

Put $b=\lfloor\alpha n\rfloor$ and $D=\lfloor b/16\rfloor$.
For an arbitrary charge $c\in\F_p^{2n}$ we study $Mz=c$ even when it
is inconsistent. For $Q\subseteq[n]$, $|Q|\le D$, define
\begin{align}
 L_p(Q)&=\{h\in\F_p^{2n}:\wt h\le b,\ 
                   \supp(M^{\mathsf T}h)\subseteq Q\},\notag\\
 \cA_c(Q)&=\{v\in\F_p^Q:
   (M^{\mathsf T}h)_Q\cdot v=h\cdot c\text{ for all }h\in L_p(Q)\},
       \label{eq:table}\\
 E_p(Q)&=\bigcup_{h\in L_p(Q)}\supp h .\notag
\end{align}
Here weight counts nonzero coordinates. A \emph{scope} is a set of
coordinate indices. The table on a scope lists the allowed tuples.
Even an inconsistent system can have nonempty tables on small scopes.
For instance, if $E_p(Q)=\varnothing$, the table on $Q$ is all of
$\F_p^Q$.

\begin{lemma}[Projection and protected rows]\label{lem:tables}
The sets $\cA_c(Q)$ are nonempty affine spaces and project onto one
another for nested scopes. They satisfy every row whose variables lie
in the scope. Moreover $|E_p(Q)|\le |Q|$. Given $v\in\cA_c(Q)$ and
any set $P$ of at most $b$ rows, there is a vector $z$ with $z_Q=v$
and $(Mz)_P=c_P$.
\end{lemma}
\begin{proof}
For $\wt h\le 2b$, each unique neighbor of $\supp h$ contributes
a nonzero coordinate to $M^{\mathsf T}h$. Thus
$\wt h\le\wt(M^{\mathsf T}h)$. Every witness in $L_p(Q)$ has
weight at most $|Q|$. A sum of two has weight at most $2D\le b$,
so $L_p(Q)$ is a subspace and $M^{\mathsf T}$ is injective there.
The right sides therefore define a linear functional on its image.
Extending this functional gives a solution. For $Q'\subseteq Q$
let $V$ be the image of $L_p(Q)$ inside $\F_p^Q$ and identify
$\F_p^{Q'}$ with the coordinate subspace by zero extension.
Then $V\cap\F_p^{Q'}$ is precisely the image of $L_p(Q')$.
For $v'\in\cA_c(Q')$ the functional defined by $v'$ agrees with
the one on $V$ on this intersection. Extend the joint functional
from $V+\F_p^{Q'}$ to $\F_p^Q$. Its representing vector is an
allowed extension of $v'$. Projection in the other direction follows
by keeping fewer witnesses. The unit vector of a row is a witness
whenever the row is supported in the scope.

For any partial union of witness supports, a column unique in that
union is unique in a witness containing its incident row, hence lies
in $Q$. A first partial union exceeding $|Q|$ would have size at most
$2|Q|$, violating~\eqref{eq:exp}. This proves the bound on $E_p(Q)$.
Finally a linear functional annihilating the map
$z\mapsto((Mz)_P,z_Q)$ has row coefficients $h$ supported in $P$
and column coefficients $-(M^{\mathsf T}h)_Q$ with
$\supp M^{\mathsf T}h\subseteq Q$. By~\eqref{eq:table} it vanishes
on $(c_P,v)$. The image criterion for a linear map proves completion.
\end{proof}

\subsection{One block per word}

For $w=p_L\cdots p_0$ use $z_j\in\F_{p_j}^n$ for $0\le j\le L$
and $u_j\in\F_{p_j}^{2n}$ for $j<L$. Set $u_L=0$ as a constant.
For a vector $u$ of length $2n$ put
$\beta(u)_a=\ind_{(u_{2a-1},u_{2a})\ne(0,0)}$.
Read each bit in the receiving field. With an activation bit $\sigma$
the equations are
\begin{equation}\label{eq:chain}
 Mz_j=c_j+u_j,\qquad
 c_0=I_{p_0}e_1\sigma,\qquad
 c_{j+1}=I_{p_{j+1}}\beta(u_j)\quad(0\le j<L),
\end{equation}
where the first equation holds also at $j=L$ and $e_1$ is the first
coordinate vector. The indices decrease in the order of a short proof.
For $w=23$ the field $2$ first extracts $\beta(u_0)=0$ and field $3$
then extracts $\sigma=0$. Generally, from $u_j=0$,
\eqref{eq:dual} forces $u_{j-1}=0$ if $j>0$ and $\sigma=0$ if $j=0$.
The active block is inconsistent. The inactive block has the all-zero
decoded solution.

\hl{Boolean representation}
Represent each scalar symbol of $z_j,u_j$ by the difference of two
separately one-hot encoded elements of $\F_{p_j}$. Include the usual
at-least-one and pairwise at-most-one clauses for each share. For each
row forbid every tuple of share values and any incident activation bit
that violates the row. A forbidden tuple gives a clause excluding the
simultaneous choices of its indicators and bit. There is no auxiliary
bit for $\beta$. Thus every row has constant scope. Each $z$ symbol
occurs at most sixteen times at the row level, and each $u$ symbol
occurs in its own row and at most one next row. The number of clauses
per relation is bounded in terms of the field set.

\hl{Selectors}
For each $W_i$ take disjoint copies of its word blocks with separate
activation bits and impose exactly one active bit within the test.
Conjoin all tests on disjoint variables. The list is fixed, so the
selector clauses also have bounded width and occurrence. The resulting
formula has size $\Theta(n)$. For an empty list use a single active
one-letter block at a fresh prime outside $S$. Only the formula uses
this extra prime. No proof field is added.

\begin{lemma}[Short proofs in the prescribed order]\label{lem:easy}
If $W_i\subseteq R(a)$ for some $i$, the tree cost is
$O(n^2\log(2n))$ for the fixed list.
\end{lemma}
\begin{proof}
Query all the activation bits of that test. A forbidden selector choice
gives a local contradiction. Otherwise fix an embedding of the active
word. At the position for $p_j$, the equations have $u_j=0$ by a
constant or by earlier clauses. Work in $\F_{p_j}$. A share value
is the linear sum of its indicators weighted by the corresponding
values. Each received bit $\beta$ is a constant-size sum of tuple
indicators. Thus each row, with $u_j$ removed, is a polynomial of
bounded expanded size. Use the entire original row as the scope of
this deduction. In particular retain the indicators for $u_j$ and
the earlier clauses forcing its entries to zero even when the desired
polynomial no longer depends on those indicators.

A polynomial of bounded scope and bounded formal degree vanishing
on every Boolean assignment satisfying the clauses on that scope has
a constant-cost derivation here.
In detail, let $f$ be this polynomial and let $e_v$ be the full
indicator of a Boolean assignment $v$. If $v$ violates a local clause,
$e_v$ is a multiple of its axiom, and $e_v f$ can be derived term by
term. For an allowed $v$, idempotence and $x\bar x=0$ derive
$e_v f-e_v f(v)$ by reducing each term. Since $f(v)=0$ this again
gives $e_v f$. Summing over $v$ and using $x+\bar x=1$ gives $f$.
The number of bits and the degree in this argument are bounded by
constants independent of $n$.

For $j>0$ publish the clauses forbidding unequal shares of each
coordinate of $u_{j-1}$. For each clause separately, form the row sum
given by the relevant row of $H_{p_j}$. It yields $\beta(u_{j-1})_a=0$
by~\eqref{eq:dual}. If the two shares for a coordinate are $X,Y$,
the message excluding values $v\ne w$ is
$\neg X_v\vee\neg Y_w$. Its falsifying units force the bit to be one,
giving the required local contradiction. At $j=0$ the sum gives
$1=0$. If this occurs before the terminal position, publish the empty
clause. A balanced sum of $2n$ bounded-size rows costs $O(n\log(2n))$
because the total expanded size on each level is $O(n)$. There are
$O(n)$ separately paid tasks and a constant number of branches.
\end{proof}

\section{Why a missing word costs exponentially much}\label{sec:lower}

Suppose no test passes at $(\tree,a)$. In each test select one missing
word, fix the selector accordingly and satisfy every inactive block
by setting both shares to zero values. It suffices to lower-bound the
resulting disjoint conjunction of active blocks. Every one of their
words fails to embed. The same description covers the fresh-prime
construction. We first work with decoded symbols.

\subsection{Moving the unsolved equation}

A \emph{cut at $j$} in an active block consists of the following data.
All equations at indices less than $j$ have actual solutions fixed,
with the resulting $c_j$ a nonzero marked vector, that is, a nonzero
element of $\im I_{p_j}$. At $j=0$ the charge is $I_{p_0}e_1$.
The variables $z_j$ use the tables $\cA_{c_j}$, and $u_j$ and all
symbols at larger indices are fixed to zero. The live field is $p_j$.
A tuple on at most $D$ coordinates is allowed if it agrees with all
fixed values and its live part belongs to the corresponding table.
For several blocks use the product of these conditions with a total
scope bound $D$. All input relations hold on their scopes for large
$n$. The live equation holds locally by Lemma~\ref{lem:tables},
and equations above it have both sides zero. No global solution at
the live index is presumed.

\begin{lemma}[Moving a cut]\label{lem:move}
If $j<L$, every allowed tuple on at most $D$ coordinates at a cut at
$j$ remains allowed at some cut at $j+1$. The earlier fixed data can
be retained.
\end{lemma}
\begin{proof}
Let $Q,Q'$ be the selected columns of $z_j,z_{j+1}$ respectively.
Let $B$ be the indices selected in $u_j$. Both the selected
entries of $u_j$ and those of $z_{j+1}$ have to stay zero.
For each marked row capable of testing $Q'$, its charge bit
depends on two entries of $u_j$. Protect exactly these rows in
addition to $B$ by taking
\[
 P=B\ \cup\!\!\!\bigcup_{\{a:\ r_{p_{j+1}}(a)\in E_{p_{j+1}}(Q')\}}
     \{2a-1,2a\}.
\]
By Lemma~\ref{lem:tables}, $|P|\le |B|+2|Q'|\le2D\le b$. Complete $z_j$ to a
vector $z^*$ agreeing with the tuple on $Q$ and satisfying
$(Mz^*)_P=(c_j)_P$. Put $u_j^*=Mz^*-c_j$. It vanishes on $P$ and
is nonzero, since $H_{p_j}u_j^*=-H_{p_j}c_j\ne0$. Thus at
least one pair contributes a bit equal to one, which stays nonzero
in the receiving field. The next charge $I_{p_{j+1}}\beta(u_j^*)$ is therefore nonzero and
vanishes on $E_{p_{j+1}}(Q')$. Every witness for $Q'$ has zero
right side, so the selected zeros of $z_{j+1}$ remain allowed.
All other selected values have been retained.
\end{proof}

If a tuple on $J$ has been fixed, keep only cuts allowing that tuple.
At each such cut, take the fiber over that tuple in the tables on
$J\cup Q$ and project to $Q$ disjoint from $J$. Through size $D-|J|$
these are nonempty affine tables projecting onto one another, by
Lemma~\ref{lem:tables}. Lemma~\ref{lem:move} applies with $J$ included
in the protected tuple. It may choose a different new cut for each
tuple. This order of quantifiers will be important.

\subsection{A local obstruction for a different characteristic}

Fix an integer $d\ge1$. We give the algebraic argument in a form that permits several live
blocks, including repeated live primes. Work over a field of
characteristic $\ell$ and extend it to a splitting field $K$ for the
roots of unity used below. Every coordinate ranges over some
$\F_p$ with $p\ne\ell$. Suppose each scope of size at most $3d$ has
a nonempty table, a product of affine spaces over the respective
prime fields, and projection onto any smaller scope gives exactly its
table. Fixed coordinates may be substituted first.

Let $R_d^*$ be the $K$-space of functions on the full product spanned
by functions depending on at most $d$ coordinates. In particular,
a sum may use many more than $d$ coordinates overall.
\Needspace{7\baselineskip}
\begin{lemma}[Character quotient]\label{lem:char}
There is a linear map $\pi$ on $R_d^*$ with $\pi(1)\ne0$ such that
\begin{enumerate}
\item for a function $f$ on a scope of size at most $d$, $\pi(f)=0$
exactly when $f$ vanishes on that table,
\item if $f\in R_{d-1}^*$ and $\pi(f)=0$, then $\pi(uf)=0$ for every
function $u$ of one coordinate.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a primitive $p$th root $\zeta_p$ for each occurring $p$.
The characters $\chi_\gamma(x)=\prod_i\zeta_{p_i}^{\gamma_i x_i}$
form a basis of functions on the product, by the geometric sum
identity and invertibility of its order in $K$. Those of weight at
most $d$ form a basis of $R_d^*$.

Identify two such characters when their ratio is constant on the table
of their joint support. Write $\gamma\sim\eta$
and denote that constant by $c_{\gamma\eta}$. The table is nonempty,
so the constant is unique. If $\gamma\sim\eta\sim\theta$, both
ratios hold on the union of the three supports, of size at most $3d$.
Surjective projection onto the joint scope of $\gamma,\theta$ gives
$\gamma\sim\theta$ and
$c_{\gamma\theta}=c_{\gamma\eta}c_{\eta\theta}$.
Reflexivity and symmetry are immediate. With $\mathcal C$ the class
set, choose one representative $\eta_C$ per class and define
\[
 \pi:R_d^*\longrightarrow K^{\mathcal C},\qquad
 \pi(\chi_\gamma)=c_{\gamma\eta_C}\,e_C\quad(\gamma\in C),
\]
where $e_C$ is the standard basis vector. In particular $1$ survives.

On any one scope, restriction to its table identifies exactly these
characters up to the same scalars. Indeed the table is a coset of a
finite additive subgroup. Distinct characters of that subgroup are
linearly independent over $K$ by orthogonality, since $\ell$ does
not divide its order. This proves (i).

Inside $R_{d-1}^*$ the kernel is spanned by differences
$\chi_\gamma-c\chi_\eta$ of proportional characters with both
weights at most $d-1$. Multiply by a one-coordinate character.
Both new weights are at most $d$, and the ratio remains $c$ on the
old joint scope enlarged by that coordinate. Projecting to the new
joint support handles cancellations. Expanding $u$ proves (ii).
\end{proof}

\begin{corollary}[Small deductions]\label{cor:small}
Suppose each original bit in a PCR deduction is a constant or a Boolean
function of one coordinate. Suppose every monomial after substitution depends on at most $d-1$
coordinates, and every premise is supported on a scope of at most
$d$ coordinates and vanishes on its table. Then any conclusion
depending on at most $d$ coordinates vanishes on its table. There
is no bound on the number of tuples in a table.
\end{corollary}
\begin{proof}
Interpret each polynomial as a function. The initial images are in
the kernel, including the Boolean and complement axioms. Linear
combinations preserve the kernel and multiplication uses
Lemma~\ref{lem:char}(ii). Apply part (i) to the conclusion.
\end{proof}

\subsection{Controlling queries and wide lines}

Take $d=\lfloor D/5\rfloor$, $H=\lfloor(d-1)/2\rfloor$ and
$J_0=\lfloor D/8\rfloor$. In particular $3d+J_0\le D$.
The term \emph{pair} below refers to the two shares of one scalar
symbol. Write $p_{\max}$ for the largest prime used by the blocks.

\begin{lemma}[A short path and a common restriction]\label{lem:path}
Put $\epsilon=\alpha/(1280p_{\max})$. If a tree proof of the
restricted conjunction of active blocks costs less than
$\exp(\epsilon n)$, then for all sufficiently large $n$ there are
\begin{enumerate}
\item a tuple on $J$ with $|J|\le J_0$ allowed at the initial product
of cuts at zero, and a fixing of both shares of these symbols realizing
the tuple,
\item a fixing of one share of each other pair, and
\item a flat derivation on $a$ for the restricted input in which each task
is a native deduction of its clause monomial, including $1$ at the
end. Each surviving monomial in each line and each published clause
touches fewer than $H$ remaining pairs.
\end{enumerate}
\end{lemma}
\begin{proof}
Follow a path. On the first query to a pair, take a child with at
most half the remaining leaves. Choose a decoded value extending the
previous tuple at cut zero by projection. Either answer to any one-hot
bit of either share is compatible with that value. Choose a share
value realizing the answer and determine the other share by the
difference. Fix the entire pair privately. On later queries to it take
the forced child. Each fresh pair halves the leaf count, so at most
$\log_2(\text{number of leaves})\le J_0$ pairs are needed,
since $\epsilon/\log 2<\alpha/128=\lim J_0/n$.
Thus every projection just used is within the scope bound. Further restrict each task on it
by all these fixings. At the leaf we have a flat proof. Apply
Lemma~\ref{lem:guard} with empty assignment separately to its tasks
to replace certificates by native deductions of clause monomials.
This conversion precedes any support estimate.

Independently on each untouched pair, choose a share uniformly and
assign it a uniform field value, setting all its indicators. For any
fixed formal monomial touching that pair, one of its factors is set
to zero with probability at least $1/(2p_{\max})$. This holds also
for complemented indicators. For a monomial on at least $H$ pairs
the survival probability is at most $\exp(-H/(2p_{\max}))$.
Include all clause monomials and all expanded lines, with multiplicity.
By the quadratic estimate in Lemma~\ref{lem:guard} summed over the
path, their number is $O((2+N+\exp(\epsilon n))^2)$. This counts each
input and published clause monomial as well. Since $N=O(n)$ and
$H/n\to\alpha/160$, the probability of retaining any wide term is
at most
\[
 O\left((2+N+e^{\epsilon n})^2 e^{-H/(2p_{\max})}\right)=o(1),
 \qquad 2\epsilon<\frac{\alpha}{320p_{\max}}.
\]
Choose a single restriction killing every wide term. Restrict all deductions,
discarding satisfied exports. Restriction cannot enlarge a support.
Each free share is now in bijection with the decoded value, so in the
functional interpretation each remaining indicator depends on just
one decoded symbol. This random fixing imposes no constraint on the
decoded values of untouched pairs.
\end{proof}

\subsection{Reading the schedule backwards}

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
The upper bound for trees is Lemma~\ref{lem:easy}. Assume a missing
word has been selected in every test as at the start of this section.
Suppose the original tree cost less than $\exp(\epsilon n/2)$,
with $\epsilon$ as in Lemma~\ref{lem:path}. Fixing the selectors and
inactive blocks multiplies cost by at most a constant, so for large
$n$ the lemma applies. Keep its tuple on $J$ fixed. For each missing word $p_L\cdots p_0$
define
\begin{equation}\label{eq:reverse}
 k_{h+1}=0,\qquad k_i=k_{i+1}+\ind_{p_{k_{i+1}}\in A_i}
 \quad(i=h,h-1,\ldots,1).
\end{equation}
This is greedy subsequence matching from the right. It never reaches
$L+1$, since that would embed the word. For example, the word $232$
is missing from $\{2,3\}\{2,3\}$. The scan gives $k_3=0$, $k_2=1$
and $k_1=2$. At the second phase moving from index zero to one
changes the live field from $2$ to $3$, which is still allowed there.
We therefore compare the live field with that of the \emph{individual
task}. No task in a batch can use the output of another task there.

We prove by forward induction on $i$ that every conclusion of phase
$i$ vanishes locally at every product of cuts allowing $J$ with indices
$j\le k_{i+1}$ in their respective blocks. The conclusion means the
clause monomial for an export and $1$ for the terminal task.

Suppose this fails at a particular product. Fix an allowed tuple making
the conclusion nonzero on its full scope, including every pair
mentioned by the restricted clause \emph{before} substituting
cut-dependent constants. For the terminal task this scope is empty.
Include $J$ with its fixed values. The total scope has size at most
$H+J_0\le D$. For each block whose
live field equals the task field $\ell$, move the cut once by
Lemma~\ref{lem:move}, retaining this tuple. The new index is at most
$k_i$. Indeed if $j<k_{i+1}$ there is room already, and if
$j=k_{i+1}$ then $\ell\in A_i$ gives an increment in~\eqref{eq:reverse}.
In particular no move runs off a block. Consecutive letters differ,
so all live fields now differ from $\ell$. Blocks already of a
different characteristic stay put.

Every earlier clause premise holds at this new product by the
induction hypothesis, since $k_i\le k_{r+1}$ for $r<i$.
Input relations hold locally. Each tuple in the conditioned table
on the remaining scope of a premise lifts to an allowed tuple on
its full scope by adjoining the cut constants and the values on $J$.
Thus the premise continues to vanish after substitution. The tables
project through size $3d$ because $3d+J_0\le D$. Every remaining
bit is a single-coordinate function or a constant, and all terms
have support less than $H\le d$.
Corollary~\ref{cor:small} forces the conclusion to vanish on the new
table, contradicting the retained tuple. This proves the induction.
At $i=h$ the initial product allows $J$, and $1$ cannot vanish there.
Hence every rejected tree has exponential cost. The proof also applies
to a single fresh-prime block. Equations~\eqref{eq:flat}--\eqref{eq:ctx}
transfer both bounds to the other modes, since the minima are finite
and polynomial conversions preserve an exponential lower bound up to
a constant in its exponent.
\end{proof}

\section{Which schedules can succeed together?}\label{sec:laws}

For a family indexed by $n$ of size $\Theta(n)$, put a schedule in
$P,T,G$ when its flat, tree, guarded cost, respectively, is polynomial
in $n$. The polynomial can depend on the schedule. Call a triple
\emph{robust} for that family if, for every mode and every excluded
schedule, the cost is at least $2^{c n}$ for some $c>0$ and all
sufficiently large $n$. This is an extra property of a realization.
An excluded schedule in general need only fail to have a polynomial
bound. Define
\[
 \Root(T)=\{a:\text{some }p\in A_h\text{ has }a[p]\in T\}.
\]
Call a language upward if $a$ in the language and $R(a)\subseteq R(b)$
imply that $b$ is in it.

\Needspace{10\baselineskip}
\begin{theorem}[Simultaneous languages]\label{thm:laws}
A triple occurs as the polynomial languages of one family exactly when
$P,T$ are upward and
\begin{equation}\label{eq:sandwich}
 \Root(T)\subseteq P\subseteq T,\qquad G=\{a:aS\in P\}.
\end{equation}
It admits a robust realization exactly when these conditions hold with
$P=\Root(T)$. Every realizable triple is a componentwise intersection
of finitely many robustly realizable triples. In the general construction
each excluded resource has exponential cost on an infinite
subsequence that can depend on the resource.
All realizing families here can have bounded width and occurrence.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:order} and Proposition~\ref{prop:choice} give the
necessary conditions. For a robust realization, if $a[p]\notin T$
for every $p\in A_h$, the minimum of their costs is eventually
exponential, as the set of choices is finite. This proves the extra
equality.

First realize an arbitrary upward tree language $T$. Insertion of
phases preserves it. Higman's theorem on the finite alphabet of
nonempty subsets of $S$ gives finitely many generating schedules
$a_1,\ldots,a_m$ under ordinary subsequence inclusion of phases.
Consequently $a\in T$ exactly when some $R(a_i)\subseteq R(a)$.
The forward implication uses the generating subsequence, the reverse
uses upwardness. Theorem~\ref{thm:tests} with these tests, including
the empty list for $T=\varnothing$, realizes the robust triple.

For the general case let $\cU$ consist of the successful resources in
the proposed triple. It is upward under~\eqref{eq:order}. Indeed
replace guarded resources by augmented flat ones. Flat-to-flat,
flat-to-tree and tree-to-tree comparisons follow by total profile
inclusion and $P\subseteq T$. For a tree-to-flat comparison with
$R(a)\subseteq R(b[q])$, membership $a\in T$ implies $b[q]\in T$
and hence $b\in P$. Apply Higman's theorem separately in each
mode to obtain generators $x_1,\ldots,x_m$ for $\cU$. A phase
subsequence comparison is valid also after appending $S$.

For every choice $(U_1,\ldots,U_m)\in\prod_i\cV(x_i)$, realize the
single list of tests $U_1,\ldots,U_m$ by Theorem~\ref{thm:tests}.
Every resulting triple contains $\cU$, since a resource above $x_i$
covers every choice of $U_i$ by some representative. For $y\notin\cU$
each $x_i$ fails to simulate into $y$. Choose $U_i$ missed by every
representative of $y$ for each $i$. This particular list excludes $y$.
The intersection is therefore exact, using at most
$\prod_i|\cV(x_i)|$ factors. For no generators take one empty list.

Cycle through the finite list of realizing families, using the
$n$th input of the selected family at index $n$. The sizes remain $\Theta(n)$ and a finite maximum of
polynomial bounds is polynomially bounded. Each exclusion is witnessed
on a whole residue class by the exponential bound of one factor.
\end{proof}

\begin{example}[A field chosen anew at every size]\label{ex:cycle}
Let $S=\{2,3\}$. Use the active block for $2$ at even sizes and for
$3$ at odd sizes. The flat schedule $\{2,3\}$ succeeds without exchange.
Neither fixed terminal field succeeds on the entire family. Thus
$\Root(T)\subsetneq P$. On the other hand the single test
$W=\{2,3\}$, comprising two one-letter words on the same input, has
a robust realization with $\{2,3\}\in T\setminus P$.
\end{example}

\begin{corollary}[Two and three fields]\label{cor:two}
For two fields every robustly realizable flat language is a disjunction
of at most two single-word tests on $R(a)$. With three fields some
such languages require conjunctions.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:laws} and the finite list for $T$. For each test $W$,
\[
 \exists q\in A_h:\ W\subseteq R(a[q])
 \quad\Longleftrightarrow\quad
 \exists p\in S:\ \{\red(wp):w\in W\}\subseteq R(a).
\]
Take $p=q$ going right. Going left use $q=p$ when possible.
If $p$ is unavailable last, all the extended words fit before the
last phase and any terminal choice works. Over two fields reduced
words ending in the same letter are ordered by suffix. Keep the longest
in each conjunction, then the shortest for each ending in the
disjunction. For distinct $p,q,r$ take $W=\{pr,qr\}$.
The schedule $\{p,q\}\{r\}$ passes. If a disjunction of single-word tests recognized this language,
one witnessing word would have length at most two. The schedule
spelling it with singleton phases would then be accepted, although
it cannot contain both $pr$ and $qr$.
\end{proof}

\section{The minimum number of batches}\label{sec:counts}

For $\varnothing\ne A\subseteq S$ let $f(A),t(A),g(A)$ be the least
$i\ge0$ for which $A^{i+1}$ belongs to $P,T,G$ respectively. The
exponent counts the $i$ export batches and one terminal phase.
In the guarded case coverage still ranges over $S$. Value $\infty$
means that no \emph{fixed} budget works. Set
$d^-=\max(d-1,0)$ for finite $d$, with
$\infty^-=\infty+1=\infty$. Call a threshold triple
\emph{robustly realizable} if some realizing family has eventual
exponential cost at every unsuccessful repeated resource, in each
of the three modes. This definition tests only repeated schedules.

\Needspace{24\baselineskip}
\begin{theorem}[Joint threshold classification]\label{thm:counts}
Three functions $f,t,g$ from the nonempty subsets of $S$ to
$\Ninf$ occur for one family exactly under the following conditions.
\begin{enumerate}
\item All three are antitone under inclusion. On a singleton they
take values in $\{0,\infty\}$ and $f=t$.
\item At every nonempty $A$,
\begin{equation}\label{eq:gap}
 t(A)\le f(A)\le t(A)+1,\qquad g(A)\le f(A)^-,\qquad g(S)=f(S)^-.
\end{equation}
\item If $f(S)=0$ then $g(B)=0$ for every nonempty $B$. Also
\begin{equation}\label{eq:zero}
 t(A)=0,\quad |A\setminus B|\le 1\quad\Longrightarrow\quad g(B)=0
 \quad(A,B\ne\varnothing).
\end{equation}
\end{enumerate}
Robust realizability is equivalent to imposing the following
three additional conditions.
In~\eqref{eq:r1} take $|A|\ge2$, as required by (i).
\begin{align}
 f(A)=0&\ \Longrightarrow\ \exists p\in A:\ f(\{p\})=0,
       \label{eq:r0}\\
 f(A)=1&\ \Longrightarrow\ \exists p\in A:\ g(A\setminus\{p\})=0,
       \label{eq:r1}\\
 g(A)<\infty&\ \Longrightarrow\ \exists p\in S:\
                  f(A\cup\{p\})\le g(A)+1.\label{eq:rg}
\end{align}
In this case a realization robust on all schedules exists.
\end{theorem}

\hl{Necessity}
Adding allowed fields preserves a proof. Repeating a singleton prefix
adds no reduced words, and a fixed last field permits flattening.
A flat proof is a one-leaf tree. A tree on $A^{i+1}$ flattens with
one extra phase by appending any fixed terminal field in $A$ and
using~\eqref{eq:order}. Guarded cost at budget $i$ is flat cost on
$A^{i+1}S$ up to polynomial factors. For $f(A)=k\ge1$ finite, the
schedule $A^kS$ contains $A^{k+1}$ phase by phase. For $k=0$ use
coverage alone. At $A=S$ a guarded budget $i$ is exactly a flat
budget $i+1$ up to polynomial cost, giving the equality even when
$f(S)=\infty$. These facts give (i) and (ii). If $f(S)=0$, coverage alone
suffices. For~\eqref{eq:zero}, use a missing field as the coverage
field, or any field if none is missing. The first phase $B$ together
with this one choice contains all required one-letter words.

For robust rejection at failed repeated schedules, choose a terminal
field occurring infinitely often in short flat proofs of a successful
schedule. Any repeated resource simulating this fixed choice has short
proofs on that subsequence, so must succeed. At zero batches this
gives~\eqref{eq:r0}. When $f(A)=1$ we have $|A|\ge2$ and
$R(A\{p\})=R((A\setminus\{p\})\{p\})$, giving~\eqref{eq:r1} by
coverage. For $j=g(A)<\infty$ fix an infinitely recurring last field
in the augmented flat schedule $A^{j+1}S$. Enlarge all its fixed-choice
phases to $A\cup\{p\}$ to obtain~\eqref{eq:rg}.

\subsection{A table of realizing tests}

We prove both converses by computing what each test forces at other
sets of fields. In the following notation the exponent zero denotes
an empty prefix. Define
\[
 D_i(A)=R(A^{i+1}),\qquad U_i(A,p)=R(A^i\{p\}).
\]
For a nonempty $B\subseteq S$ write $[d:E]$ for $d$ when condition
$E$ holds and $\infty$ otherwise. Each row of Table~\ref{tab:tests}
gives the thresholds of the robust realization of \emph{one} test.

\begin{table}[ht]
\centering\small
\caption{The effect of one test at $B$. In the last row $E=A\cup\{p\}$
and $H=A\setminus\{p\}$ if $i=1$, $H=A$ otherwise.}\label{tab:tests}
\begin{tabular}{@{}lccc@{}}
\toprule
Test & $f(B)$ & $t(B)$ & $g(B)$\\
\midrule
$\{p\}$ & $[0:p\in B]$ & $[0:p\in B]$ & $0$\\
$D_0(A)$ & $[1:A\subseteq B]$ & $[0:A\subseteq B]$
 & $[0:|A\setminus B|\le 1]$\\
$D_i(A)$ & $[i+1:A\subseteq B]$ & $[i:A\subseteq B]$
 & $[i:A\subseteq B]$\\
$U_i(A,p)$ & $[i:E\subseteq B]$ & $[i:E\subseteq B]$
 & $[i-1:H\subseteq B]$\\
\bottomrule
\end{tabular}
\end{table}

The middle rows require $|A|\ge2$, the third also $i\ge1$.
In the last row $i\ge1$ and either $|A|\ge2$ or $i=1$ and $p\notin A$.
For verification, $D_i(A)$ contains all reduced words of length at most
$i+1$ over $A$. With two or more letters its longest words have
different endings. A flat terminal choice at equal length cannot
accommodate them all. For $i\ge1$ every letter occurs before the
end of a word, so must lie in the repeated prefix for coverage.
At $i=0$ coverage can supply one missing letter. A single required
letter can always be supplied by coverage alone.

For $U_i(A,p)$ the maximum length is $i+1$, the set of letters is
$E$, and the set of letters occurring in nonfinal positions is $H$.
For $i\ge2$ each letter of $A$ can be placed before a different letter of
$A$ in the prefix. These observations give the lower bounds in the
last row. Choosing $p$ last attains them. In the coverage case with
$i=1$ a prefix occurrence of $p$ can be dropped since the only word
starting with it is then the one-letter word $p$. This proves the
table. A disjunction of tests takes componentwise minima by
Theorem~\ref{thm:tests}.

\subsection{Sufficiency and the cost of varying with size}

\hl{Realization with exponential rejection}
Assume (i)--(iii) and~\eqref{eq:r0}--\eqref{eq:rg}. Build a single
list as follows, taking the indicated test for each nonempty $A$ when
the condition applies.
\begin{enumerate}
\item For $t(A)<\infty$ take $D_{t(A)}(A)$, using the one-letter
row for a singleton.
\item For $f(A)=0$ take $\{p\}$ from~\eqref{eq:r0}.
For $1\le i=f(A)<\infty$ take $U_i(A,p)$ with $p\in A$ chosen
by~\eqref{eq:r1} when $i=1$, arbitrarily otherwise.
\item For $j=g(A)<\infty$ with $f(A)>j+1$, take
$U_{j+1}(A,p)$ with $p$ from~\eqref{eq:rg}. Necessarily $p\notin A$.
If $f(A)\le j+1$ the flat success already gives the desired guarded
bound.
\end{enumerate}
Every requested finite threshold is met. To see that none is improved
unintentionally, inspect Table~\ref{tab:tests}. For the tree tests use
$f(A)\le t(A)+1$, $g(A)\le t(A)$ and~\eqref{eq:zero}, with (iii)
for a successful singleton. For flat tests at budget zero use
\eqref{eq:r0} and (iii). At one batch the smaller prefix
$A\setminus\{p\}$ has $g(A\setminus\{p\})=0$ by~\eqref{eq:r1}. At two or more batches
use $g(A)\le f(A)^-$. For the last group $E=A\cup\{p\}$ has
$f(E)\le j+1$ and $H=A$ has $g(H)=j$. In all cases antitonicity
extends the check to larger $B$. This gives the robust converse.

\hl{General realization}
We now assume only (i)--(iii). We keep the same three groups of tests
but allow the choice of $p$ to vary among several lists. Every list
meets the desired finite upper bounds, possibly at smaller budgets.
We will ensure that for any fixed $B$ at least one list has exactly
the prescribed thresholds there. In fact a single list can do this
simultaneously for every $B$ on a chain $\mathcal C$ of subsets
ordered by inclusion. Only nonempty $B$ need to be considered.

\begin{enumerate}
\item For $f(A)=0$, choose $p$ in the smallest nonempty difference
$A\setminus B$ along the chain, or anywhere in $A$ if no such
difference occurs. At a chain member, $p\in B$ now implies
$A\subseteq B$. Thus no flat or tree success is added too soon.
All guarded counts are already zero by (iii).
\item For $f(A)=1$, if some difference $A\setminus B$ is a singleton
$\{q\}$, choose $p\in A$ different from $q$. Such a $q$ is unique
along a chain and $|A|\ge2$. Otherwise take any $p\in A$.
Then $A\setminus\{p\}\subseteq B$ implies $A\subseteq B$ on the
chain, so $g(B)=0$ follows from $g(A)\le f(A)^-=0$.
\item For $j=g(A)<\infty$ with $f(A)>j+1$, we have $A\ne S$ by
\eqref{eq:gap}. Choose $p$ outside the largest proper member of the
chain containing $A$, or anywhere outside $A$ if there is none.
For a chain member $B$, $A\cup\{p\}\subseteq B$ now requires $B=S$.
Here $f(S)\le j+1$ follows from $f(S)^-=g(S)\le j$. The guarded
entry still uses $H=A$.
\end{enumerate}

The other entries obey the prescribed bounds by the table argument. Take a
chain cover of the nonempty subsets and one list per chain. Each
list gives a family robust on all schedules. Cycle through these
families as in Theorem~\ref{thm:laws}. Their threshold vectors combine
by coordinatewise maximum, since feasible budgets are upward closed
and any smaller budget fails exponentially in at least one recurring
family. This proves Theorem~\ref{thm:counts}.

\Needspace{9\baselineskip}
\begin{theorem}[Sharp number of factors]\label{thm:sharp}
For $s=|S|$, the largest, over all realizable threshold triples, of
the least number of robustly realizable threshold triples whose coordinatewise
maximum equals the given triple is
\[
 \binom{s}{\lfloor s/2\rfloor}.
\]
Here the number of factors is positive. It counts a representation
of the threshold data, independently of the formula size.
\end{theorem}
\begin{proof}
For the upper bound use the symmetric chain decomposition of the
Boolean lattice \cite{dB}. To recall the induction, start with the
empty ground set. When adding $z$ to an $s$-element set, split the
two copies of a chain $C_l\subset\cdots\subset C_{s-l}$ with
$|C_i|=i$ into
\[
 C_l,\ldots,C_{s-l},\,C_{s-l}\cup\{z\}
 \quad\text{and}\quad
 C_l\cup\{z\},\ldots,C_{s-l-1}\cup\{z\},
\]
omitting an empty second chain. Both have endpoint sizes summing to
$s+1$. Each chain meets the middle level exactly once. The preceding
construction needs at most one factor for each chain.

For $s\ge2$ put $r=\lfloor s/2\rfloor+1$ and take $g\equiv0$,
with $f(A)=t(A)=0$ for $|A|\ge r$ and $\infty$ otherwise. These
data satisfy (i)--(iii). In any maximum representation let $Z$ be
the set of fields $p$ for which the chosen factor has singleton
flat threshold zero. Every $r$-set has flat threshold zero in every factor, so
by~\eqref{eq:r0} it meets $Z$. Hence $|S\setminus Z|\le r-1$.
Every $(r-1)$-set must have a nonzero flat threshold in some factor
and therefore be disjoint from its $Z$ by antitonicity. It must equal
that factor's entire complement $S\setminus Z$. Distinct sets need
distinct factors, proving the bound. For $s=1$ one factor suffices by the one-chain construction.
\end{proof}

\begin{example}[Four fields]
Take $S=\{2,3,5,7\}$ and require three fields for flat and tree
success, as in the lower bound. For each two-element set $B$, form a
factor using the two separate one-letter tests $\{p\}$ for
$p\in S\setminus B$. This factor succeeds at zero flat and tree
batches precisely when the available set meets $S\setminus B$.
Coverage succeeds at zero for every nonempty set. Cycling through
the six factors gives the required thresholds. Each $B$ fails in
exactly its own factor among these six.
\end{example}

\Needspace{14\baselineskip}
\section{Scope of the classification}

The one-batch gap $t(A)\le f(A)\le t(A)+1$ measures the benefit of
choosing the terminal field separately on different branches. It does
not bound how many earlier exchanges a proof can need. For example,
with $A=\{2,3\}$ the tests $D_i(A)$ have tree threshold $i$ and flat
threshold $i+1$ for every $i\ge0$. The same two fields therefore
admit arbitrarily large fixed minimum budgets as the family varies.

Three conventions determine the scope of the results. Messages are
clauses with expanded PCR certificates. Queries are charged and reveal
one original bit, including one-hot indicators. Guarded proofs have
one additional paid coverage refutation in the ambient field set.
The tests can be implemented by polynomial-time constructible
families. The classification itself ranges over arbitrary families
and fixed schedules. Neither the finite profile algorithm nor the
threshold classification decides the cost of a given CNF or of
schedules whose length grows with its size.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{9\baselineskip}
\begingroup\normalsize\linespread{0.99}\selectfont
\phantomsection
\endgroup
\end{document}